\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Three and four polynomial unknowns in positive characteristic},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}

\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries Three and four polynomial unknowns in positive characteristic}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We represent computably enumerable relations on a
univariate polynomial ring over a finite field using three
unknowns after adjoining two indeterminates.
We pack a system supplied by Demeyer's theorem into
coefficients of one unknown and separate them by the
Frobenius map.
A third additional indeterminate allows four unknowns of
degree two in odd characteristic and degree three in
characteristic two.
In this second construction, interpolation at groups of
concurrent lines separates the required products.
The right sides are affine in the inputs and the fibres
over the fraction field are affine spaces.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}
Demeyer~\cite{Demeyer92f} identifies computably enumerable
relations over a univariate polynomial ring over a finite
field with Diophantine relations there. His theorem supplies
a system without a specified bound on its number of variables.
We ask whether adjoining polynomial indeterminates allows
a uniform small bound. The method works with a fixed
number of indeterminates even as the relation varies.

\begin{definition}
For a finite field \(k\) of characteristic \(p\), the input
ring is \(D=k[T]\). The witness rings are \(D[U,V]\)
and \(D[U,V,W]\), respectively. A test is an existential
equation on a tuple from the input ring with all quantified
variables in the indicated witness ring. Its degree is
measured in the quantified variables.
\end{definition}
\begin{restated}{th:fields92}
Let \(k\) be a finite field of characteristic \(p\), let \(D=k[T]\),
and fix a computably enumerable relation \(\mathcal E\subset D^l\),
\(l\ge1\). Put \(r=2\) for \(p\ne2\) and \(r=3\) for \(p=2\).
On inputs \(\mathbf e\in D^l\), each of the following tests
represents membership in \(\mathcal E\).
\begin{enumerate}
\item Over \(D[U,V]\) use three unknowns and one equation
\[
       A X^Q+B X^r-U^N Y-V^N Z=C(\mathbf e),
\]
where \(Q>r\) is a power of \(p\).
\item Over \(D[U,V,W]\) use four unknowns and one equation
\[
       A X^r-U^N Y-V^N Z-W^N H=C(\mathbf e).
\]
\end{enumerate}
All coefficients, exponents and affine linear maps \(C\) are fixed
for each test. The fibres over the fraction field are affine spaces
of dimensions two and three respectively. When there is a solution,
the ring points are Zariski dense. Both tests still work upon
adjoining arbitrarily many further polynomial indeterminates.
\end{restated}

\begin{figure}[ht]
\centering
\begin{tikzcd}
  \text{circuit over }k[T]\arrow[r]&
  \text{coefficients of }X\arrow[d]\\
  \text{one equation}&
  \text{truncated polynomial identity}\arrow[l]
\end{tikzcd}
\caption{Each extra indeterminate contributes a modulus.
One multiplier for each modulus lifts the identity to the
polynomial ring.}
\label{fig:box92}
\end{figure}
Figure~\ref{fig:box92} gives the role of the extra variables.
For example, over \(\F_2\) a form \(X=x_0 V^2+x_1 U^2\)
has coefficient \(x_0^2x_1\) at \(U^2V^4\) in \(X^3\),
since \(X^2=x_0^2V^4+x_1^2U^4\).
Such ordered products substitute for multiplication gates
in characteristic two. We use an earlier construction on
monomial curves~\cite{Full56} for comparison. External
numbers refer to that manuscript. The statements do not
bound the number of unknowns needed over \(k[T]\) itself.

\section[Three or four unknowns in positive characteristic]{Three or four unknowns over ordinary polynomial rings in positive characteristic}
\label{sec:fields92}

Over a finite field we can dispense with the choice of a set of
primes. The input will be a polynomial in one indeterminate.
Demeyer's representation theorem supplies a system over this
univariate ring. We use two more indeterminates to put all its
unknowns into the coefficients of a single polynomial. With three
more indeterminates one can also keep the degree small.

\begin{theorem}\label{th:fields92}
Let \(k\) be a finite field of characteristic \(p\), let \(D=k[T]\),
and fix a computably enumerable relation \(\mathcal E\subset D^l\),
\(l\ge1\). Put \(r=2\) for \(p\ne2\) and \(r=3\) for \(p=2\).
On inputs \(\mathbf e\in D^l\), each of the following tests
represents membership in \(\mathcal E\).
\begin{enumerate}
\item Over \(D[U,V]\) use three unknowns and one equation
\begin{equation}\label{eq:three92f}
       A X^Q+B X^r-U^N Y-V^N Z=C(\mathbf e),
\end{equation}
where \(Q>r\) is a power of \(p\).
\item Over \(D[U,V,W]\) use four unknowns and one equation
\begin{equation}\label{eq:four92f}
       A X^r-U^N Y-V^N Z-W^N H=C(\mathbf e).
\end{equation}
\end{enumerate}
All coefficients, exponents and affine linear maps \(C\) are fixed
for each test. The fibres over the fraction field are affine spaces
of dimensions two and three respectively. When there is a solution,
the ring points are Zariski dense. Both tests still work upon
adjoining arbitrarily many further polynomial indeterminates.
\end{theorem}

In particular one may fix a single left side for each ring and
take a computably enumerable complete set of inputs, even restricting
the input to \(T^n\). In odd characteristic the degree in the
second assertion is optimal, since linear equations reduce to ideal
membership. The indeterminates in the coefficients matter. The
theorem gives no undecidability assertion over \(k[T]\) with just
three unknowns.

\subsection{The source equations and the coefficient pairing}

By Demeyer~\cite[\S5]{Demeyer92f} the relation is Diophantine over
\(D\). We require only the existence of a representation. The
following operations are effective once it is supplied. We claim
that one can use a finite system
\begin{equation}\label{eq:source92f}
       B_j(\mathbf x)=b_j(\mathbf e),\qquad 1\le j\le m ,
\end{equation}
where the \(b_j\) are affine linear over \(D\). The \(B_j\) are
linear combinations over \(D\) of \(x_i x_a\) in odd characteristic
and of \(x_i^2x_a\) in characteristic two. We allow equal indices.

Indeed introduce a variable for every wire of an arithmetic circuit
and a variable \(x_0\) satisfying \(x_0^r=1\). In odd characteristic
represent a wire by \(x_i/x_0\) and homogenise all instructions to
degree two. In characteristic two represent it again by
\(w_i=x_i/x_0\) and include a wire for its square, with equation
\(x_{i'}x_0^2=x_i^2x_0\). Impose \(w_iw_j=w_a\) by
\(x_i^2x_{j'}=x_0^2x_{a'}\), using injectivity of squaring.
Additions, constants and inputs use \(x_i x_0^2\).
The extra wires for squares need no further copies.
Taking \(x_0=1\) gives the converse. Write \(n\ge2\) for the
total number of variables, padding if necessary.

For either \(d=2\) or \(d=3\), write \(S\) for the graded polynomial
ring in \(d\) indeterminates over \(D\), all of degree one. Use
\[
  \mathcal R=S/(U^N,V^N)\quad\text{or}\quad
  S/(U^N,V^N,W^N)
\]
respectively, and write \(\Theta\) for the product of the
\((N-1)\)-st powers of the indeterminates, \(s=d(N-1)\).
A \(D\)-linear functional \(\lambda\) on \(S_j\), with \(j<N\),
is represented by a unique element of \(\mathcal R_{s-j}\)
through \([\Theta]A F=\lambda(F)\). Indeed the monomial bases
pair by complementary exponents. Always take representatives
with exponents below \(N\). Equality in the quotient lifts
to the displayed equations with one multiplier for each modulus.

\subsection{Two indeterminates for the coefficients}

Use \(d=2\), set \(q=m-1\), and index the variables from \(0\)
to \(n-1\). Choose
\[
 d_i=(q+2)5^i,\qquad k_0=d_{n-1},\qquad I=\{d_i:0\le i<n\}.
\]
In particular \(I\) has no consecutive elements. For each source
monomial let \(b\) be \(d_i+d_a\) or \(2d_i+d_a\) respectively.
By base five expansion these integers are distinct for unordered
pairs in the first case and ordered pairs in the second. Their
intervals \([b,b+q]\) are disjoint. For
\[
                 H(\mathbf x)=\sum_i x_i U^{d_i}V^{k_0-d_i}
\]
the coefficient of \(U^b V^{r k_0-b}\) in \(H^r\) is the
corresponding source monomial multiplied by a unit. This unit is
two for unequal indices in odd characteristic and one otherwise,
since in characteristic two \(H^3=H^2H\).

Choose \(Q\) a power of \(p\) exceeding \(r,k_0,q+1\).
Take \(N>Q k_0+q+1\). In the coefficient pairing let
\(A\) represent the functional in degree \(Q k_0+q+1\)
whose only nonzero entries are
\[
  U^{Q a}V^{Q(k_0-a)+q+1}\longmapsto T^a,
               \qquad 0\le a\le k_0,\quad a\notin I.
\]
Let \(B\) represent the functional in degree \(r k_0+q\)
such that for \(G_j=U^{j-1}V^{q+1-j}\),
\[
                  [\Theta] B G_j H(\mathbf x)^r=B_j(\mathbf x).
\]
It exists by assigning the coefficients at exponents \(b+j-1\)
of \(U\) and dividing by the indicated units. Let \(C(\mathbf e)\)
represent in degree \(q\) the functional \(G_j\mapsto b_j(\mathbf e)\).

Suppose \(A X^Q+B X^r=C(\mathbf e)\) in \(\mathcal R\).
If the first nonzero homogeneous part \(X_j\) occurs in degree
\(j<k_0\), degree \(s-q-1-Q(k_0-j)\) gives \(A X_j^Q=0\).
Indeed the term with \(B\) begins strictly later. Write
\(X_j=\sum_a z_a U^a V^{j-a}\). Multiply by
\(U^{Qh}V^{Q(k_0-j-h)+q+1}\) for \(h=0,1\) and take
the coefficient of \(\Theta\). We obtain
\[
                     \sum_{a:\,a+h\notin I} T^{a+h} z_a^Q=0 .
\]
The powers of \(T\) in different summands are disjoint modulo \(Q\).
Since \(a,a+1\) cannot both lie in \(I\), every \(z_a=0\),
a contradiction. At degree \(k_0\) the same test with \(h=0\)
and the equation in degree \(s-q-1\) show that
\(X_{k_0}=H(\mathbf x)\). At degree \(s-q\) no term of \(A X^Q\)
occurs, because the characteristic is \(p\) and \(Q>1\).
Pairing with the \(G_j\) therefore gives \eqref{eq:source92f}.

Conversely take \(X=H(\mathbf x)\) from a solution of that system.
Then \(A X^Q=0\) in the quotient. Indeed after multiplication
by any monomial of degree \(q+1<Q\), the exponent of \(U\)
cannot hit a forbidden multiple of \(Q\). Also \(B X^r=C(\mathbf e)\)
by the pairing. This proves \eqref{eq:three92f}.

\subsection{Four unknowns of small degree}

We now take \(d=3\) and work first over \(K=k(T)\).
The sum of real squares in Lemma~109.3 is unavailable.
Instead we isolate each evaluation separately. To leave enough
freedom for the arithmetic relations, we make several lines of
each group meet at the same point at infinity.

\begin{lemma}\label{lem:poles92f}
Fix \(n\ge2\) and \(b\ge n-1\). One can choose \(n\) monic
polynomials \(f_i(z)\) of degree \(b\) over \(K\), each split
with simple roots, with all root sets disjoint. Writing
\(g_i=\prod_{a\ne i}f_a\), we can require that the following
polynomials be linearly independent:
\[
 \begin{cases}
   g_i g_j\quad(i\le j),& p\ne2,\\
   g_i^2 g_j\quad(i,j\ \text{ordered}),&p=2 .
 \end{cases}
\]
\end{lemma}
\begin{proof}
For each \(i\) require the matrix
\((1/f_j(\alpha))_{\alpha:\, f_i(\alpha)=0,\ j\ne i}\)
to have column rank \(n-1\). These are nonempty open conditions
on the ordered roots. Indeed with the other groups fixed, the
rational functions \(1/f_j\) for \(j\ne i\) are independent by
their disjoint poles. Evaluation vectors away from the poles
therefore span \(K^{n-1}\), even after excluding finitely many
arguments, and we can choose \(b\) distinct roots for \(f_i\).
The open conditions meet because the space of ordered roots
is irreducible, and its \(K\)-points are dense since \(K\)
is infinite. Enumeration makes the choice effective.

Divide a proposed relation by \((\prod_i f_i)^r\).
At the roots of \(f_i\) only the diagonal term has pole order
\(r\), so its coefficient vanishes. Multiply the remaining
relation by \(f_i^{r-1}\) and evaluate there. In the cubic case
the terms with \(i\) only in the second position disappear.
In either case the rank condition forces the coefficients
with first index \(i\) to vanish, taking the unordered pairs
in either order for the quadratic case.
\end{proof}

Choose \(m\) distinct marked points on \(W=0\) in the projective
plane, all representing nonvertical directions. At each such
point choose \(b=n\) lines of each of \(n\) groups with that
direction. In local affine coordinates centred at the point
their equations have the form \(u-\alpha v=0\), with \(v\)
a local equation for \(W=0\). Choose the intercepts \(\alpha\)
by Lemma~\ref{lem:poles92f} independently at each marked point.
Put \(R_0=(n-1)b\). In every group add \(R_0+1\) further lines
with new directions, each used only once. Arrange that there
are no triple intersections in the affine plane. This last
condition is also nonempty open on the intercepts, since each
line may avoid finitely many previously specified affine points.
The same open-set argument allows all conditions simultaneously.

Write \(F_i\) for the product of the lines of group \(i\),
\(P_i=\prod_{a\ne i}F_a\), and \(k_1=(n-1)(mb+R_0+1)\)
for their common degree. Let \(\mathcal P\) consist of the
affine intersections between different groups, represented by
\(W=1\). The degree-\(k_1\) forms through \(\mathcal P\) have
basis \(P_i\), and no nonzero form of smaller degree passes
through \(\mathcal P\). Indeed on each added line of group
\(i\) there are \(k_1\) distinct prescribed points. Thus a
form of degree \(k_1\) restricts to a multiple of \(P_i\).
The multiples agree at intersections of added lines of that
group, and \(P_i\) does not vanish there. Subtracting those
multiples for all groups gives a form vanishing on all added
lines. For a form of smaller degree this holds directly.
On each of the other lines we now have \(k_1-R_0\) prescribed
affine points and \(R_0+1\) further zeros from its own group.
All lines therefore divide the form, forcing it to be zero.
Independence follows by restriction to the added lines.

At each marked point \(P_i\) vanishes to order \(R_0\).
Its first homogeneous part in the local coordinates is, up to
a nonzero scalar, the homogenisation of \(g_i\) in the lemma.
Let \(H_1,\ldots,H_n\) be a \(D\)-basis for the module of forms
of degree \(k_1\) over \(D\) through \(\mathcal P\), found by
clearing denominators and using Smith reduction over \(k[T]\).
This gives a basis over \(K\) as well. The corresponding products
of first homogeneous parts of the \(H_i\) are still independent.
For quadrics this is the invertible change on the symmetric
square. For cubics in characteristic two the two factors change
by the entrywise square of the basis matrix and by the basis
matrix itself. Both changes are invertible.

Write \(H(\mathbf x)=\sum_i x_iH_i\) and choose
\(q\ge rR_0+1+\#\mathcal P+m\).
At the \(j\)-th marked point take a linear functional on local
homogeneous terms of degree \(rR_0\) whose value on \(H(\mathbf x)^r\)
is \(B_j(\mathbf x)\). This is possible by the independence just
proved and the same coefficient units as in the three-variable
case. Use one fixed affine chart at each point and the corresponding
representative \(p_j\) in homogeneous coordinates. Applying this
functional to the degree-\(rR_0\) term of the dehomogenised form
defines a \(K\)-linear functional \(\lambda_j\) in degree \(rk_1+q\).
It vanishes on multiples of \(W^{rR_0+1}\), and
\[
        \lambda_j(G H(\mathbf x)^r)=G(p_j)B_j(\mathbf x)
                       \qquad (G\in S_q).
\]
Define the functional in degree \(rk_1+q\)
\[
                \lambda(F)=\sum_{a\in\mathcal P} F(a)
                                    +\sum_{j=1}^m\lambda_j(F).
\]
Take \(N>rk_1+q\). After multiplication by one common
nonzero element of \(D\) clearing denominators, use the pairing
to represent \(\lambda\) by \(A\) and the functional
\(G\mapsto\sum_j G(p_j)b_j(\mathbf e)\) by \(C(\mathbf e)\).

Suppose \(AX^r=C(\mathbf e)\) in the quotient.
For the lowest nonzero part \(X_i\) with \(i\le k_1\), pair
the component of degree \(s-q-r(k_1-i)\) with a form \(G\)
of degree \(q+r(k_1-i)\) divisible by \(W^{rR_0+1}\).
The right side contributes zero even when \(i=k_1\).
Cancelling the common denominator yields
\[
                  \sum_{a\in\mathcal P}G(a)X_i(a)^r=0 .
\]
We may use tests over \(K\). To isolate a given point take
one line through each of the others avoiding that point and
multiply the product by the remaining power of \(W\).
Thus \(X_i\) vanishes on \(\mathcal P\). There is no part of
degree below \(k_1\), and \(X_{k_1}=H(\mathbf x)\) with
\(\mathbf x\in D^n\), allowing the zero vector.
At degree \(s-q\) the full pairing now yields
\[
              \sum_j G(p_j)(B_j(\mathbf x)-b_j(\mathbf e))=0 .
\]
The marked points can be separated by binary forms of degree
\(q\), giving \eqref{eq:source92f}. Conversely set
\(X=H(\mathbf x)\) for any solution of that system. The last
pairing gives the required equality in the quotient, since both
sides are homogeneous of degree \(s-q\).

\begin{proof}[Completion of the proof of Theorem~\ref{th:fields92}]
The lifts give the stated equations. The coefficients of their
linear variables are nonzero, so over the fraction field one
can eliminate \(Y\). At a solution translate any of the other
variables independently by multiples of \(U^N\) and solve for
\(Y\) again. This produces a dense set, since a product of
infinite subsets is dense in affine space. Evaluation at zero
in any additional polynomial indeterminates proves the final
assertion.
\end{proof}

\subsection{Changing the input ring or the constant field}

\begin{corollary}\label{cor:axis92f}
For arbitrary inputs from the respective ambient polynomial rings
one can define the inverse image of \(\mathcal E\) under restriction
to the \(T\)-axis with the same witness counts and degrees in the
witnesses. The right side need no longer be affine in the inputs.

There are also tests for any computably enumerable relation on
\(\F_p[T]^l\), with coefficients over \(\F_p\), that work
simultaneously for every constant field \(k\) containing
\(\overline{\F}_p\). At inputs in \(k[T]^l\) they reject everything
outside \(\F_p[T]^l\).
\end{corollary}
\begin{proof}
For the first assertion apply the theorem to the single computably
enumerable relation
\[
       \{(T^a,\mathbf e^{p^a}): a\ge0,\ \mathbf e\in\mathcal E\},
\]
using componentwise powers. After obtaining \(N\), fix \(a\)
with \(p^a\ge N\) and substitute \((T^a,\mathbf z^{p^a})\)
for the inputs. Modulo the box ideal this agrees with the same
substitution after restricting \(\mathbf z\) to the axis. The tag
fixes \(a\) and taking \(p^a\)-th powers is injective.

For the second assertion use a recursive presentation of
\(\overline{\F}_p\). The given relation, viewed inside
\(\overline{\F}_p[T]^l\), is computably enumerable and invariant
under coefficientwise Frobenius. Demeyer~\cite[Theorem~11]{Demeyer92f}
supplies a definition there over \(\F_p[T]\). This definition
remains exact over \(k[T]\). Indeed a putative solution uses only
finitely many coefficients. If some input coefficient \(c\) lies
outside \(\F_p\), include also \(1/(c^p-c)\) in the finitely
generated \(\F_p\)-algebra of these coefficients. Reduction at
a maximal ideal gives a solution in \(\overline{\F}_p[T]\)
still having that coefficient outside \(\F_p\), which is impossible.
With all input coefficients in \(\F_p\), the same reduction preserves
the input itself. The other direction follows from inclusion.

Both constructions above can be made over \(\F_p[T]\) for this
definition. The lines and interpolation in the second construction
use the infinite field \(\F_p(T)\). A kernel basis obtained by Smith
reduction over \(\F_p[T]\) remains a kernel basis over \(k[T]\),
since the nonzero diagonal entries stay nonzero. The argument by
exponents modulo \(Q\) in the first construction is unchanged.
\end{proof}

\begin{corollary}\label{cor:two92f}
For the relation of Theorem~\ref{th:fields92} and all sufficiently
large pairwise coprime \(a,b,c\), the surface ring
\[
                D[S^{bc},S^{ac},S^{ab}]
\]
admits a two-unknown test \(A X^r-S^{abc}Y=C(\mathbf e)\)
with affine right side. It is soluble in \(D[S]\) at every input.
\end{corollary}
\begin{proof}
Use the second construction with box lengths \(a,b,c\), top
degree \(a+b+c-3\) and top monomial \(U^{a-1}V^{b-1}W^{c-1}\).
Only the lower bound on the lengths was used. As in
Section~109, the box quotient is the quotient of the
displayed ring by \(S^{abc}\). Indeed substituting
\(U=S^{bc},V=S^{ac},W=S^{ab}\) gives distinct residues modulo
\(abc\) for the monomial exponents in the box. Every other
monomial reduces to one of these times a positive power of
\(S^{abc}\). Each monomial on the right has exponent at least
\(abc(3-(q+3)/\min(a,b,c))\), exceeding \(abc\) for large lengths.
Thus \(X=0\) gives a solution on the normalisation.
\end{proof}

\begin{example}\label{ex:fields92}
The small computations in \path{verification92/fields92.py}
illustrate both coefficient tests. For the binary construction take
the two allowed exponents \(0,2\), \(k_0=2\) and \(q=1\).
This shorter list still has disjoint intervals and no adjacent
entries. With \(Q=4\) over \(\F_2\) and \(Q=9\) over \(\F_3\)
the script exhausts the \(64\) and \(729\) assignments of constant
coefficients through degree two. Only \(4\) and \(9\) assignments
respectively give outputs in the two allowed positions. They
read \(x_0^{r-1}x_1\) and \(x_0^r+x_1^r\).
For the pole test, take three groups of three roots each. The
script computes product ranks \(9\) and \(6\) over \(\F_{16}\)
and \(\F_{17}\) respectively.
\end{example}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}